\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The exact order in Schwartz's kernel theorem: a bilinear form of order (k,l) on R\^{}m x R\^{}n has a kernel of order at most k+l+[min(m,n)/2]+1},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}

\title{The exact order in Schwartz's kernel theorem:\\ a bilinear form of order \((k,l)\) on \(\RR^m\times\RR^n\)\\ has a kernel of order at most \(k+l+\lfloor\min(m,n)/2\rfloor+1\)}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(B(\varphi,\psi)\) be a bilinear form on test functions \(\varphi\) in \(\RR^m\) and \(\psi\) in \(\RR^n\) that can be estimated on compact sets by \(k\) derivatives of \(\varphi\) and \(l\) derivatives of \(\psi\), in the uniform norm. By Schwartz's kernel theorem it is given by a distribution \(K\) on \(\RR^m\times\RR^n\). We show that the order of \(K\) is at most \(k+l+\lfloor\min(m,n)/2\rfloor+1\), and that this number cannot be made smaller for any \(k,l,m,n\). For \(k=l=0\) it is the best number also for the kernels of bounded operators from \(L^2(\RR^n)\) to \(L^2(\RR^m)\). The usual proofs of the kernel theorem give \(k+l+m+n+1\), and a proposition of Grothendieck gives \(k+l+\min(m,n)+1\). We also show that \(K\) can be estimated by derivatives of order at most \(k\) in the first group of variables and of order at most \(l+n\) in the second one, and by \(l+\lfloor n/2\rfloor+1\) derivatives in the second one if \(k=0\) or \(m=1\). With derivatives of order at most \(k+a\) in the first group and \(l+b\) in the second one, where \(a,b\ge1\), such an estimate is true for all \(B\) if and only if \(a/m+b/n>1/2\). The main tool, as in the work of Varopoulos on tensor algebras, is an inequality of Littlewood for bilinear forms in finitely many variables.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(X\subseteq\RR^m\) and \(Y\subseteq\RR^n\) be open and not empty. For functions \(\varphi\) on \(X\) and \(\psi\) on \(Y\) we write \((\varphi\otimes\psi)(x,y)=\varphi(x)\psi(y)\). By Schwartz's kernel theorem \cite{Sch50} for every separately continuous bilinear form \(B\) on \(C_c^\infty(X)\times C_c^\infty(Y)\) there is exactly one distribution \(K\in\cD'(X\times Y)\), the \emph{kernel} of \(B\), with
\[
B(\varphi,\psi)=K(\varphi\otimes\psi)\qquad(\varphi\in C_c^\infty(X),\ \psi\in C_c^\infty(Y)) .
\]
How singular can \(K\) be? Let \(\|\varphi\|_k\) be the maximum of \(\sup|\partial^\alpha\varphi|\) over all \(\alpha\) with \(|\alpha|\le k\), and suppose that for all compact sets \(M\subset X\) and \(L\subset Y\) there is a number \(A\) with
\begin{equation}\label{e:hypothesis}
|B(\varphi,\psi)|\le A\,\|\varphi\|_k\|\psi\|_l\qquad(\varphi\in C_c^\infty(M),\ \psi\in C_c^\infty(L)) .
\end{equation}
In this sense \(B\) is a bilinear form of order \((k,l)\). The order of \(K\) is at most \(N\) if for every compact set \(Q\subset X\times Y\) there is a number \(C\) with \(|K(H)|\le C\|H\|_N\) for all \(H\in C_c^\infty(Q)\), and the order is the smallest number \(N\ge0\) with this property. The usual proofs of the kernel theorem give a bound for it. Gask \cite[p.~330]{Gas60} gets \(k+l+m+n+2\) in our notation, and Peetre \cite[p.~118]{Pee60} gets \(k+l+m+n+1\) for \(m=n\), a number that also H\"ormander's proof \cite[Theorem~5.2.1, pp.~129, 130]{HorI} gives. We determine the best number.

\begin{theorem}\label{thm:order}
Let \(k,l\ge0\) be integers, and let \(B\) satisfy \eqref{e:hypothesis}. The order of its kernel \(K\) is at most
\[
k+l+\kappa,\qquad\kappa=\Bigl\lfloor\frac{\min(m,n)}2\Bigr\rfloor+1 .
\]
This is the best number: for all \(m,n\ge1\) and \(k,l\ge0\) there is a bilinear form with
\begin{equation}\label{e:global}
|B(\varphi,\psi)|\le\|\varphi\|_k\|\psi\|_l\qquad(\varphi\in C_c^\infty(\RR^m),\ \psi\in C_c^\infty(\RR^n))
\end{equation}
whose kernel has exactly the order \(k+l+\kappa\). We can choose it such that also \(|B(\varphi,\psi)|\le\|\varphi\|_{H^k}\|\psi\|_{H^l}\), where \(\|\varphi\|_{H^k}^2\) is the sum of the numbers \(\|\partial^\alpha\varphi\|_{L^2}^2\) with \(|\alpha|\le k\). For \(k=l=0\) this is \(|B(\varphi,\psi)|\le\|\varphi\|_{L^2}\|\psi\|_{L^2}\).
\end{theorem}

So a bounded operator on \(L^2(\RR^n)\), or from \(C_0(\RR^n)\) to \(L^1(\RR^m)\), has a kernel whose order is at most \(\kappa\). If the kernel is \(u(x-y)\), where \(u\) is homogeneous of degree \(-n\) and smooth outside \(0\), then its order is at most \(1\). By the theorem it can be \(\lfloor n/2\rfloor+1\) for other bounded operators on \(L^2(\RR^n)\).

In the second theorem we distinguish the two groups of variables.

\begin{theorem}\label{thm:mixed}
Let \(B\) satisfy \eqref{e:hypothesis}, and let \(r=l+\lfloor n/2\rfloor+1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all compact sets \(M\subset X\) and \(L\subset Y\) there is a number \(C\) with
\[
|K(H)|\le C\max_{|\alpha|\le k,\,|\beta|\le l+n}\sup|\partial_x^\alpha\partial_y^\beta H|\qquad(H\in C_c^\infty(M\times L)) .
\]
If \(k=0\) or \(m=1\), then this is true with \(r\) in place of \(l+n\).
\item Let \(a,b\ge1\) be integers with \(a/m+b/n>1/2\). Then the estimate in \textup{(a)} is true with \(|\alpha|\le k+a\) and \(|\beta|\le l+b\) in place of \(|\alpha|\le k\) and \(|\beta|\le l+n\).
\item Let \(a,b\ge0\) be integers with \(a/m+b/n\le1/2\). Then there is a bilinear form with \eqref{e:global} for which the estimate with \(|\alpha|\le k+a\) and \(|\beta|\le l+b\) is false.
\end{enumerate}
\end{theorem}

By (c) for \(a=0\) and \(b=\lfloor n/2\rfloor\) the number \(r\) cannot be replaced by \(r-1\), for any \(k,l,m,n\). So \(r\) is the best number in (a) if \(k=0\), if \(m=1\), and if \(n\le2\), because then \(r=l+n\). For \(k\ge1\), \(m\ge2\) and \(n\ge3\) we do not know whether \(r\) can take the place of \(l+n\) (see Remark~\ref{rem:cotype}). If at least one derivative more than in \eqref{e:hypothesis} is allowed in both groups of variables, then (b) and (c) give the complete answer. For example, for \(m=2\) one more derivative in each group is sufficient for every \(n\).

Estimates as in (a) with larger numbers are known. By a proposition of Grothendieck \cite[Chap.~II, pp.~29--31, Prop.~5]{Gro55} a function on the torus \(\mathbb T^n\) with values in a Banach space \(E\) and with continuous derivatives of order at most \(l+n+1\) is a sum \(\sum\lambda_i\psi_ia_i\) with \(\sum|\lambda_i|<\infty\) and with bounded sequences \((\psi_i)\) in \(C^l(\mathbb T^n)\) and \((a_i)\) in \(E\). If \(E\) consists of \(k\) times differentiable functions of \(x\), then this gives (a) with \(l+n+1\) in place of \(l+n\), for all \(k\) and \(m\). So the order of \(K\) is at most \(k+l+\min(m,n)+1\). Anto\-ni\'c, Erceg and Mi\v sur \cite{AEM21,Mis17} proved (a) with \(n(l+2)\) or \(l+2n\) in place of \(l+n\) and expected that better numbers are possible \cite[p.~37]{Mis17}. They apply the estimate to H-distributions. These are kernels of forms with \(k=0\) and \(l=\lfloor d/2\rfloor+1\) on \(\RR^d\times S^{d-1}\), and by \cite[pp.~38, 39]{Mis17} they have order \(0\) in \(x\) and order at most \(l+2d\) in the variable on the sphere. By (a) the second number can be replaced by \(d+1\).

For \(k=l=0\) some cases are known in a dual form. Varopoulos \cite[Theorem~7.1.1]{Var67} proved for \(n=1\) that a function on \(\mathbb T^m\times\mathbb T\) that satisfies a H\"older condition with an exponent greater than \(1/2\) is a sum \(\sum\varphi_i\otimes\psi_i\) with continuous functions such that \(\sum\sup|\varphi_i|\sup|\psi_i|<\infty\), and that the exponent \(1/2\) is not sufficient. He uses a dyadic decomposition together with the inequality for matrices in Lemma~\ref{lem:littlewood} below. His counterexamples are made of one matrix for exponents less than \(1/2\), and they are functions of \(x+y\) for the exponent \(1/2\) \cite[pp.~85, 91--94, 99]{Var67}. We follow this method for the upper bounds, and for the lower bounds we combine matrices of many scales. For forms that are bounded on \(L^2\) and for \(m=n\), Theorem~\ref{thm:order} says for which \(N\) all kernels \(H\in C_c^N(\RR^n\times\RR^n)\) define operators of trace class. It is known that \(N>n/2\) is sufficient and that for even \(n\) the number \(N=n/2\) is not \cite[Corollary~4.2, Remark~4.5]{DR14}. We do not know a source for the general case. If \(B\) is bounded for the norms of the Sobolev spaces \(H^k\) and \(H^l\), then (a) with \(r\) in place of \(l+n\) is easy for all \(k\) and \(m\), because the embedding of \(H_0^{l+s}\) into \(H_0^l\) on a bounded open set is a Hilbert--Schmidt operator for \(s>n/2\) \cite[Satz~4]{Mau61}. So the difficulty in the upper bounds is the uniform norm.

The idea of the proof is simple. We expand a test function \(H\) on \(X\times Y\) into dyadic pieces that are trigonometric polynomials of degree about \(2^J\). Such a polynomial is a combination of about \(2^{Jm}\cdot2^{Jn}\) products, whose coefficients are its values at the points of a grid. If we estimate the values of \(B\) at these products one by one, then we lose the number of the products. But \eqref{e:hypothesis} says more about the matrix \((b_{pq})\) of these values. It gives a bound for the numbers \(|\sum b_{pq}s_pt_q|\) for all \(s_p\) and \(t_q\) of absolute value at most \(1\). If this bound is \(1\) and the matrix has \(P\) rows and \(Q\) columns, then \(\sum|b_{pq}|\le\sqrt{3\min(P,Q)}\) by an inequality of Littlewood. So we lose only the square root of the smaller one of the numbers \(2^{Jm}\) and \(2^{Jn}\). For a unitary matrix whose entries have the same absolute value this loss really occurs. The examples are made of such matrices. If \(\min(m,n)\) is even, then one scale is not sufficient. We use many scales in one test function, and arrange them such that the parts of the test function have disjoint supports.

Large parts of these two theorems are also in Section~4.2 of our book \cite{Dist26}, with similar proofs of the upper bounds. The last statement of Theorem~\ref{thm:order} is there for \(k=l=0\) and \(m=n\), and of the parts (b) and (c) of Theorem~\ref{thm:mixed} it has only special cases. The construction in Section~\ref{sec:lower} is not in the book.

\section{Tools}\label{sec:tools}

\begin{lemma}[Littlewood \cite{Lit30}]\label{lem:littlewood}
Let \(v_1,\dots,v_Q\) be bounded complex measures on the same space, and suppose that the total variation of \(\sum t_qv_q\) is at most \(1\) for all complex numbers \(t_1,\dots,t_Q\) with \(|t_q|\le1\). Then the sum of the total variations of \(v_1,\dots,v_Q\) is at most \(\sqrt{3Q}\).

In particular let \((b_{pq})\) be a complex \(P\times Q\)-matrix with \(|\sum b_{pq}s_pt_q|\le1\) for all \(s_p\) and \(t_q\) with \(|s_p|\le1\) and \(|t_q|\le1\). Then \(\sum|b_{pq}|\le\sqrt{3\min(P,Q)}\).
\end{lemma}

\begin{proof}
Let \(s_1,\dots,s_Q\) be independent random signs, with the expectation \(\EE\). For complex numbers \(z_q\) let \(S=\sum s_qz_q\) and \(\sigma^2=\sum|z_q|^2\). We have \(\EE|S|^2=\sigma^2\), and \(\EE|S|^4\le3\sigma^4\), as one sees by expanding the product. By H\"older's inequality \(\EE|S|^2\le(\EE|S|)^{2/3}(\EE|S|^4)^{1/3}\). So \(\sigma\le\sqrt3\,\EE|S|\), and
\[
\sum_q|z_q|\le\sqrt Q\,\sigma\le\sqrt{3Q}\;\EE\Bigl|\sum_qs_qz_q\Bigr| .
\]
Let \(\mu\) be the sum of the absolute values \(|v_q|\), and let \(v_q=g_q\mu\). We take \(z_q=g_q(x)\) and integrate with respect to \(\mu\). The integral of the left side is the sum of the total variations. The integral of the right side is \(\sqrt{3Q}\) times the mean value of the total variation of \(\sum s_qv_q\), which is at most \(1\).

The columns of the matrix are measures on a set with \(P\) points. So the last statement follows by symmetry.
\end{proof}

The inequality for matrices is Littlewood's. The first statement is a form of a theorem of Orlicz \cite{Orl33} on unconditionally convergent series in \(L^1\).

\emph{Trigonometric polynomials.} Let \(v\in C_c^\infty(\RR)\) be a function with \(0\le v\le1\), with \(v=1\) on \([-1,1]\) and with \(v=0\) outside \((-2,2)\). For an integer \(N\ge1\) let \(w_N(t)=\sum_{\nu\in\ZZ}v(\nu/N)e^{i\nu t}\). More generally, for \(\omega\in C_c^\infty(\RR)\) there is a number \(C\) with
\begin{equation}\label{e:trigkernel}
\Bigl|\sum_{\nu\in\ZZ}\omega(\nu/N)e^{i\nu t}\Bigr|\le\frac{CN}{(1+N|t|)^2}\qquad(|t|\le\pi,\ N\ge1) .
\end{equation}
For the sum has at most \(CN\) terms, and if we multiply it by \((e^{it}-1)^2\), then we get a sum of the same kind with the second differences of \(\nu\mapsto\omega(\nu/N)\), which are at most \(CN^{-2}\).

Let \(d\ge1\). For \(x\in\RR^d\) let \(W_N(x)=w_N(x_1)\cdots w_N(x_d)\). Let \(\Gamma_N\) be the grid of the \((4N)^d\) points of \(\frac{2\pi}{4N}\ZZ^d\) in \([0,2\pi)^d\). If the degree of a trigonometric polynomial with period \(2\pi\) is less than \(4N\) in every variable, then its mean value over \(\Gamma_N\) is its mean value over the cube \([0,2\pi]^d\). Let \(f\) be a trigonometric polynomial whose degree is at most \(N\) in every variable. Then the degree of \(z\mapsto f(z)W_N(x-z)\) is less than \(3N\), and we get
\begin{equation}\label{e:sampling}
f(x)=\sum_{z\in\Gamma_N}f(z)\,W_{N,z}(x),\qquad W_{N,z}(x)=(4N)^{-d}W_N(x-z) .
\end{equation}
Let \(\chi\in C_c^\infty(\RR^d)\) and \(j\ge0\). There is a number \(C\) with
\begin{equation}\label{e:gridnorm}
\Bigl\|\chi\sum_{z\in\Gamma_N}t_zW_{N,z}\Bigr\|_j\le CN^j\qquad(|t_z|\le1,\ N\ge1) .
\end{equation}
For \(\sup|\sum t_zW_{N,z}|\) is bounded because of \eqref{e:trigkernel}, and the derivatives are estimated by Bernstein's inequality.

For a continuous function \(f\) with period \(2\pi\) in every variable and \(j\ge0\) let
\[
P_jf(x)=(2\pi)^{-d}\int_{[-\pi,\pi]^d}f(z)\,W_{2^j}(x-z)\,dz ,
\]
and let \(\Delta_0=P_0\) and \(\Delta_j=P_j-P_{j-1}\) for \(j\ge1\). By \eqref{e:trigkernel} \(\sup|P_jf|\le C\sup|f|\). For every integer \(R\ge0\) we have
\begin{equation}\label{e:dyadic}
\sup|\Delta_jf|\le C_R\,2^{-jR}\max_{|\alpha|\le R}\sup|\partial^\alpha f|\qquad(j\ge0) .
\end{equation}
For \(R=0\) and for \(j=0\) this is clear. Let \(R\ge1\) and first \(d=1\), \(j\ge1\). The function \(\omega(s)=(is)^{-R}(v(s)-v(2s))\) belongs to \(C_c^\infty(\RR)\), because it is \(0\) for \(|s|\le1/2\), and
\[
\Delta_jf(x)=\frac{2^{-jR}}{2\pi}\int_{-\pi}^\pi f^{(R)}(z)\sum_{\nu\in\ZZ}\omega(2^{-j}\nu)\,e^{i\nu(x-z)}\,dz .
\]
So \eqref{e:trigkernel} gives \eqref{e:dyadic}. By addition we get the same bound for \(f-P_jf=\sum_{i>j}\Delta_if\). For \(d>1\) the operator \(P_j\) is the product of the operators \(P_j^{(1)},\dots,P_j^{(d)}\) in the single variables, and the bound follows from
\[
f-P_jf=\sum_{i=1}^dP_j^{(1)}\cdots P_j^{(i-1)}\bigl(f-P_j^{(i)}f\bigr) .
\]

\section{Upper bounds}\label{sec:upper}

Let \(B\) satisfy \eqref{e:hypothesis}, and let \(M\) and \(L\) be compact. Let \(M'\subset X\) and \(L'\subset Y\) be compact neighbourhoods of these sets. By a change of the scale we may assume that \(M'\times L'\subset(-\pi,\pi)^{m+n}\). Let \(\chi\in C_c^\infty(M')\) and \(\chi'\in C_c^\infty(L')\) be \(1\) in neighbourhoods of \(M\) and of \(L\), and let \(A\) be the number for \(M'\) and \(L'\). A function \(H\in C_c^\infty(M\times L)\) is extended to a function with period \(2\pi\) in every variable. We write \(\Delta_i^x\), \(\Delta_j^y\), \(P_J^x\), \(P_J^y\) for the operators in the variables \(x\) and \(y\). They and the operators \(P_J\) and \(\Delta_J\) in all variables commute with derivatives. The numbers \(C\) do not depend on \(H\).

\begin{proof}[Proof of the first statement in Theorem~\textup{\ref{thm:order}}]
Let \(s=k+l+\frac12\min(m,n)\). We use the operators \(P_J\) and \(\Delta_J\) in all \(m+n\) variables together. The degree of \(\Delta_JH\) is at most \(N=2^{J+1}\) in every variable. So by \eqref{e:sampling} in both groups of variables
\[
K\bigl((\chi\otimes\chi')\Delta_JH\bigr)=\sum_{z}\sum_{z'}\Delta_JH(z,z')\,b_{zz'},\qquad b_{zz'}=B(\chi W_{N,z},\chi'W_{N,z'}) ,
\]
where \(z\) and \(z'\) run through the grids \(\Gamma_N\) in \(\RR^m\) and in \(\RR^n\). By \eqref{e:gridnorm} we have \(|\sum b_{zz'}s_zt_{z'}|\le CA\,2^{J(k+l)}\) for all \(s_z\) and \(t_{z'}\) of absolute value at most \(1\). The matrix has \((4N)^m\) rows and \((4N)^n\) columns. So by Lemma~\ref{lem:littlewood}
\[
\bigl|K\bigl((\chi\otimes\chi')\Delta_JH\bigr)\bigr|\le CA\,2^{Js}\sup|\Delta_JH| .
\]
For \(J\to\infty\) the functions \((\chi\otimes\chi')P_JH\) converge to \((\chi\otimes\chi')H=H\) in \(C_c^\infty(M'\times L')\), because \(P_JF\to F\) uniformly for every derivative \(F\) of \(H\). Hence
\begin{equation}\label{e:besov}
|K(H)|\le CA\sum_{J\ge0}2^{Js}\sup|\Delta_JH| .
\end{equation}
Let \(R=k+l+\kappa\). By \eqref{e:dyadic} \(\sup|\Delta_JH|\le C2^{-JR}\|H\|_R\). Since \(R>s\), it follows that \(|K(H)|\le CA\|H\|_R\).
\end{proof}

The estimate \eqref{e:besov} says a little more. It means that \(K\) belongs locally to the Besov space \(B^{-s}_{1,\infty}\) with \(s=k+l+\frac12\min(m,n)\). So \(K(H)\) can be defined for all functions \(H\) with compact support that belong to a H\"older class \(C^\sigma\) with \(\sigma>s\), and \(k+l+\kappa\) is the smallest integer that is larger than \(s\).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:mixed}(a)}]
Let \(R=l+n\). For a unit vector \(\omega\) and \(\psi\in C_c^\infty(\RR^n)\) we get by \(R\) integrations by parts
\[
\psi(y)=(-1)^R\int_0^\infty\frac{t^{R-1}}{(R-1)!}\,\frac{d^R}{dt^R}\psi(y-t\omega)\,dt .
\]
Let \(|S^{n-1}|\) be the area of the unit sphere in \(\RR^n\), with \(|S^0|=2\). The mean value over all \(\omega\) is Sobolev's formula
\begin{equation}\label{e:sobolevformula}
\psi(y)=\sum_{|\beta|=R}\int E_\beta(y-s)\,\partial^\beta\psi(s)\,ds,\qquad E_\beta(z)=\frac R{\beta!\,|S^{n-1}|}\,\frac{z^\beta}{|z|^n} .
\end{equation}
The function \(E_\beta\) is homogeneous of degree \(l\) and smooth outside \(0\). So it is bounded if \(l=0\). If \(l\ge1\), then it belongs to \(C^{l-1}(\RR^n)\), and its derivatives of order \(l-1\) are Lipschitz continuous. Let \(\rho_\eps(z)=\eps^{-n}\rho(z/\eps)\) with a test function \(\rho\ge0\) with integral \(1\). The derivatives of order at most \(l\) of the functions \(E_{\beta,\eps}=E_\beta*\rho_\eps\) are bounded on every bounded set, uniformly for \(0<\eps\le1\).

Let \(\sup|\partial_x^\alpha\partial_y^\beta H|\le1\) for \(|\alpha|\le k\) and \(|\beta|\le l+n\). We regularize \(H\) in the variables \(y\). By \eqref{e:sobolevformula} we have
\[
\chi'(y)\int H(x,y-z)\,\rho_\eps(z)\,dz=\sum_{|\beta|=R}\int\partial_y^\beta H(x,s)\;\chi'(y)E_{\beta,\eps}(y-s)\,ds .
\]
For \(\eps\to0\) the left side converges to \(H\) in \(C_c^\infty(M\times L')\). The integral on the right side is a limit of Riemann sums in this space, so the value of \(K\) is
\[
\sum_{|\beta|=R}\int_LB\bigl(\partial_y^\beta H(\,\cdot\,,s),\,\chi'E_{\beta,\eps}(\,\cdot\,-s)\bigr)\,ds .
\]
This is at most \(CA\) with a number \(C\) that does not depend on \(H\) and \(\eps\). Hence \(|K(H)|\le CA\).

Next let \(k=0\), and let \(\sup|\partial_y^\beta H|\le1\) for \(|\beta|\le r\). We use the method of the proof of Theorem~\ref{thm:order} only in the variables \(y\). Let \(H_j=\Delta_j^yH\) and \(N'=2^{j+1}\). Then \(\sup|H_j|\le C2^{-jr}\). For \(z'\in\Gamma_{N'}\) the distribution \(\varphi\mapsto B(\varphi,\chi'W_{N',z'})\) is given on the interior of \(M'\) by a bounded measure \(v_{z'}\), and
\[
K(\chi'H_j)=\sum_{z'\in\Gamma_{N'}}B\bigl(H_j(\,\cdot\,,z'),\chi'W_{N',z'}\bigr)=\sum_{z'\in\Gamma_{N'}}\int H_j(x,z')\,dv_{z'}(x) .
\]
By \eqref{e:gridnorm} the total variation of \(\sum t_{z'}v_{z'}\) is at most \(AC2^{jl}\) if \(|t_{z'}|\le1\) for all \(z'\). There are \((4N')^n\) points \(z'\). So Lemma~\ref{lem:littlewood} gives \(|K(\chi'H_j)|\le CA\,2^{j(l+n/2-r)}\). Since \(l+n/2-r<0\), the sum over \(j\) is at most a constant, and the statement follows as before.

Now let \(m=1\) and \(k\ge1\). For \(f\in C_c^\infty(\RR)\) let \(If(x)=\int_{-\infty}^x\frac{(x-s)^{k-1}}{(k-1)!}f(s)\,ds\) and \(B'(f,\psi)=B(\chi If,\psi)\). If the support of \(f\) is contained in a fixed compact set, then \(\|\chi If\|_k\le C\sup|f|\). So \(B'\) satisfies the condition with \(0\) in place of \(k\). Let \(K'\) be its kernel. If \(\chi=1\) in a neighbourhood of the support of \(\varphi\), then \(\varphi=\chi I\varphi^{(k)}\). So \(K(H)=K'(\partial_x^kH)\) for all products \(H=\varphi\otimes\psi\) of this kind, and hence for all \(H\in C_c^\infty(M\times L)\), because these are limits of sums of products. The statement follows from the case \(k=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:mixed}(b)}]
Let \(\sup|\partial_x^\alpha\partial_y^\beta H|\le1\) for \(|\alpha|\le k+a\) and \(|\beta|\le l+b\), and let \(H_{ij}=\Delta_i^x\Delta_j^yH\). By \eqref{e:dyadic} in both groups of variables \(\sup|H_{ij}|\le C2^{-i(k+a)-j(l+b)}\). The degree of \(H_{ij}\) is at most \(2^{i+1}\) in \(x\) and at most \(2^{j+1}\) in \(y\). As in the proof of Theorem~\ref{thm:order}, now with grids that belong to these two degrees, we get
\[
\bigl|K\bigl((\chi\otimes\chi')H_{ij}\bigr)\bigr|\le CA\,2^{ik+jl}\min(2^{im},2^{jn})^{1/2}\sup|H_{ij}|\le CA\,2^{-ia-jb}\min(2^{im},2^{jn})^{1/2} .
\]
Since \(a,b>0\) and \(a/m+b/n>1/2\), there is a \(\theta\in[0,1]\) with \(a>\theta m/2\) and \(b>(1-\theta)n/2\). We have \(\min(u,v)\le u^\theta v^{1-\theta}\) for \(u,v>0\). So the sum over all \(i,j\ge0\) is at most \(CA\), and the statement follows as before.
\end{proof}

\section{Lower bounds}\label{sec:lower}

All lower bounds come from one construction. Its idea is that the second statement of Lemma~\ref{lem:littlewood} is exact up to a constant factor for unitary matrices whose entries have the same absolute value. For one scale an example of this kind is due to Varopoulos \cite[pp.~93, 94]{Var67}. We use such matrices for many scales.

\begin{lemma}\label{lem:scales}
Let \(k,l,a,b\ge0\) be integers with \(a/m+b/n\le1/2\). There is a number \(C\) such that for infinitely many integers \(S\ge1\) there are a bilinear form \(B\) with a kernel \(K\) and a function \(H\in C_c^\infty((0,1)^{m+n})\) with
\begin{gather}
|B(\varphi,\psi)|\le C\,\|\partial_1^k\varphi\|_{L^2((0,1)^m)}\,\|\partial_1^l\psi\|_{L^2((0,1)^n)} ,\label{e:scalesform}\\
\sup|\partial_x^\alpha\partial_y^\beta H|\le C\quad(|\alpha|\le k+a,\ |\beta|\le l+b),\qquad K(H)\ge S^{1/2} .\label{e:scalesfunction}
\end{gather}
If \(m=n\) and \(N=k+l+\lfloor n/2\rfloor\), then for the same \(S\) there are also a form \(B\) with \eqref{e:scalesform} and a function \(H\in C_c^\infty((0,1)^{2n})\) with \(\|H\|_N\le C\) and \(K(H)\ge S^{1/2}\).
\end{lemma}

\begin{proof}
Let \(h\in C_c^\infty(\RR^m)\) be the derivative \(\partial_1g\) of a real test function \(g\ne0\) with support in the open ball of radius \(1/2\), and let \(\omega\) be the multiple of \(\partial_1^kh\) with \(\int\omega\,\partial_1^kh\,dx=1\). Then \(\int\omega\,dx=0\). In the same way let \(h',\omega'\in C_c^\infty(\RR^n)\) be functions with \(\int\omega'\,\partial_1^lh'\,dy=1\) and \(\int\omega'\,dy=0\).

\emph{The cubes.} Let \(\sigma\ge1\) be an integer and \(S=\sigma^{mn}\). We divide the cube \((0,1)^m\) into \(S\) equal cubes \(Q_c\) and the cube \((0,1)^n\) into \(S\) equal cubes \(Q'_c\), where the numbers \(c\) are taken modulo \(S\). We call them blocks. Let \(e_1<e_2<\dots<e_S\) be positive integers, \(P_i=2^{mne_i}\) and \(T_i=SP_i\). For every \(i\) we divide each block into \(P_i\) equal cubes. So \((0,1)^m\) consists of \(T_i\) cubes of side \(\eps_i=T_i^{-1/m}\) with centres \(x_p^i\), and \((0,1)^n\) of \(T_i\) cubes of side \(\delta_i=T_i^{-1/n}\) with centres \(y_q^i\), \(1\le p,q\le T_i\).

\emph{The form.} Let \(w_p^i(x)=T_i^{1/2}\,\omega((x-x_p^i)/\eps_i)\). These functions have the norm \(\|\omega\|\) in \(L^2\), and for the same \(i\) their supports are disjoint. For \(i<j\) the scalar product of \(w_p^i\) and \(w_q^j\) is at most \(C_i\,\eps_j\int|w_q^j|\,dx\le C_i'\,\eps_jT_j^{-1/2}\), because the integral of \(w_q^j\) is \(0\). Here \(C_i\) and \(C_i'\) do not depend on \(e_j\). So the sum of the squares of these numbers over all \(p\) and \(q\) is at most \(C_i'^2\,T_i\,\eps_j^2\). If the numbers \(e_j\) increase fast enough, then the sum over all \(i\ne j\), \(p\) and \(q\) is at most \(\|\omega\|^4\). We choose them such that the corresponding statement is also true for the functions of \(y\) below. The norm of the Gram matrix of all functions \(w_p^i\) is then at most \(2\|\omega\|^2\), and therefore
\[
\sum_{i,p}|a_p^i(\varphi)|^2\le2\|\omega\|^2\,\|\partial_1^k\varphi\|_{L^2((0,1)^m)}^2,\qquad a_p^i(\varphi)=\int w_p^i\,\partial_1^k\varphi\,dx .
\]
In the same way we define the numbers \(b_q^i(\psi)\) with \(\omega'\), \(\delta_i\), \(y_q^i\) and \(\partial_1^l\psi\), and we get the same inequality for them. Let \(U^i=(U^i_{pq})\) be the following unitary matrix with \(T_i\) rows and columns. For every \(c\) the entries that belong to the cubes \(p\) in \(Q_c\) and \(q\) in \(Q'_{c+i}\) form a unitary matrix with \(P_i\) rows and columns whose entries have the absolute value \(P_i^{-1/2}\), for example the one of the discrete Fourier transformation. All other entries are \(0\). Let
\[
B(\varphi,\psi)=\sum_{i=1}^S\sum_{p,q}U^i_{pq}\,a_p^i(\varphi)\,b_q^i(\psi) .
\]
The inequality of Cauchy and Schwarz gives \eqref{e:scalesform} with \(C=2\|\omega\|\|\omega'\|\).

\emph{The function.} Let \(H=H_1+\dots+H_S\) with
\[
H_i(x,y)=\eps_i^{k+a}\delta_i^{l+b}\sum_{p,q}P_i^{1/2}\,\overline{U^i_{pq}}\;h\Bigl(\frac{x-x_p^i}{\eps_i}\Bigr)h'\Bigl(\frac{y-y_q^i}{\delta_i}\Bigr) .
\]
The numbers \(P_i^{1/2}\overline{U^i_{pq}}\) have the absolute value \(1\) or \(0\). The support of \(H_i\) is contained in the union of the closed sets \(\overline{Q_c\times Q'_{c+i}}\), and the supports of all terms for all \(i\), \(p\) and \(q\) are disjoint. Since \(\eps_i,\delta_i\le1\), the first part of \eqref{e:scalesfunction} follows with a number \(C\) that depends only on \(h\) and \(h'\). The part \(a_p^i\otimes b_q^i\) of the kernel depends only on the values of \(H\) in the product of the cube \(p\) and the cube \(q\). If \(U^i_{pq}\ne0\), then this product is contained in \(Q_c\times Q'_{c+i}\) for some \(c\), and in the product of the two cubes \(H\) is equal to the term of \(H_i\) with the indices \(p\) and \(q\). For the functions \(h((\,\cdot\,-x_p^i)/\eps_i)\) and \(h'((\,\cdot\,-y_q^i)/\delta_i)\) the values of \(a_p^i\) and \(b_q^i\) are \(T_i^{-1/2}\eps_i^{-k}\) and \(T_i^{-1/2}\delta_i^{-l}\). Since \(\sum_{p,q}|U^i_{pq}|^2=T_i\), we get
\[
K(H)=\sum_{i=1}^SP_i^{1/2}\,\eps_i^a\,\delta_i^b=\sum_{i=1}^SS^{-1/2}\,T_i^{1/2-a/m-b/n}\ge S^{1/2} .
\]
If \(m=n\), then \(\eps_i=\delta_i\). We replace the factor \(\eps_i^{k+a}\delta_i^{l+b}\) by \(\eps_i^N\). Then \(\|H\|_N\le C\), and
\[
K(H)=\sum_{i=1}^SP_i^{1/2}\,\eps_i^{\lfloor n/2\rfloor}=\sum_{i=1}^SS^{-1/2}\,T_i^{1/2-\lfloor n/2\rfloor/n}\ge S^{1/2} .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:mixed}(c)}]
The bilinear forms \(B\) for which there is a number \(C\) with \(|B(\varphi,\psi)|\le C\|\varphi\|_k\|\psi\|_l\) and \(|B(\varphi,\psi)|\le C\|\varphi\|_{H^k}\|\psi\|_{H^l}\) for all test functions form a Banach space, with the smallest number \(C\) as the norm. By \eqref{e:scalesform} the forms in the lemma belong to it, and their norms are bounded. By the proof of the first statement in Theorem~\ref{thm:order} \(|K(H)|\) is for every fixed \(H\) at most this norm times a number that depends only on \(H\). So for the functions \(H\) in the lemma the linear forms \(B\mapsto K(H)\) on this space are continuous, but they are not uniformly bounded. By the theorem of Banach and Steinhaus there is one form \(B\) for which the values of the kernel at these functions \(H\) are not bounded. We divide \(B\) by its norm. The supports of the functions \(H\) are contained in \([0,1]^{m+n}\), and so the estimate in (c) is false for \(B\).
\end{proof}

\begin{proof}[Proof of the second statement in Theorem~\textup{\ref{thm:order}}]
Let \(d=\min(m,n)\) and \(N=k+l+\lfloor d/2\rfloor\). We write \(\RR^m=\RR^d\times\RR^{m-d}\) and \(\RR^n=\RR^d\times\RR^{n-d}\). Let \(\tau\) and \(\tau'\) be real test functions on \(\RR^{m-d}\) and \(\RR^{n-d}\) with \(\int\tau^2=\int\tau'^2=1\); on a point we take the number \(1\). For the forms \(B\) and the functions \(H\) in the last part of the lemma for \(\RR^d\times\RR^d\) let
\[
\begin{gathered}
B^\sharp(\varphi,\psi)=B\Bigl(\int\tau(x')\,\varphi(\,\cdot\,,x')\,dx',\int\tau'(y')\,\psi(\,\cdot\,,y')\,dy'\Bigr),\\
H^\sharp\bigl((x,x'),(y,y')\bigr)=\tau(x')\,\tau'(y')\,H(x,y) .
\end{gathered}
\]
The value of the kernel of \(B^\sharp\) at \(H^\sharp\) is \(K(H)\). By the inequality of Cauchy and Schwarz \(|B^\sharp(\varphi,\psi)|\) is at most a fixed multiple of \(\|\varphi\|_{H^k}\|\psi\|_{H^l}\), and also of \(\|\varphi\|_k\|\psi\|_l\), because only the values of \(\varphi\) and \(\psi\) on two fixed compact sets are used. The norms \(\|H^\sharp\|_N\) are bounded. As in the last proof there is one form with \eqref{e:global} and with \(|B(\varphi,\psi)|\le\|\varphi\|_{H^k}\|\psi\|_{H^l}\) for which the values of the kernel at these functions \(H^\sharp\) are not bounded. So the order of its kernel is not at most \(N\), and by the first statement of the theorem it is \(N+1=k+l+\kappa\).
\end{proof}

\begin{remark}\label{rem:cotype}
Let \(k\ge1\) and \(m\ge2\). The question whether in Theorem~\ref{thm:mixed}(a) derivatives with \(|\alpha|\le k\) and \(|\beta|\le r\) are sufficient concerns the dual space \(E\) of \(C^k([0,1]^m)\). For \(Q\ge1\) let \(\sigma_Q\) be the supremum of \(\|v_1\|+\dots+\|v_Q\|\) over all \(v_1,\dots,v_Q\in E\) such that \(\|\sum t_qv_q\|\le1\) if \(|t_q|\le1\) for all \(q\). If \(\sigma_Q\le CQ^\theta\) for all \(Q\), then the proof for \(k=0\) gives the estimate with \(|\alpha|\le k\) and \(|\beta|\le r'\) for every integer \(r'>l+n\theta\). Conversely, suppose that for all forms \(B\) with \eqref{e:hypothesis} this estimate is true with a number \(r'\). By the theorem of Banach and Steinhaus we may take the same \(C\) for all \(B\) with \eqref{e:global}. Let \(y_1,\dots,y_Q\) be the points of a grid with the distance \(1/N\) in the unit cube of \(\RR^n\), where \(Q=N^n\), let \(v_1,\dots,v_Q\) be as above, and let \(\eta\in C_c^\infty(\RR^n)\) be a function with support in the ball of radius \(1/2\) and \(\partial_1^l\eta(0)=1\). For the form \(\sum v_q(\varphi)\,\partial_1^l\psi(y_q)\) and the functions \(H(x,y)=N^{-r'}\sum h_q(x)\,\eta(N(y-y_q))\) with \(\|h_q\|_k\le1\) we get \(|\sum v_q(h_q)|\le CN^{r'-l}\). So \(\sigma_Q\le CQ^{(r'-l)/n}\).

A Banach space has cotype \(q\) if \(\sum\|v_i\|^q\le C\,\EE\|\sum s_iv_i\|^q\) for all finite families of vectors \(v_i\), with random signs \(s_i\). Let \(q_E\) be the infimum of the numbers \(q\) for which \(E\) has cotype \(q\). By a theorem of Maurey and Pisier \cite[Th\'eor\`eme~1.1]{MP76} \(E\) contains the spaces \(\ell_{q_E}^Q\) up to constants that do not depend on \(Q\). So \(1-1/q_E\) is the infimum of the numbers \(\theta\) with \(\sigma_Q\le CQ^\theta\). It follows that \(r\) is sufficient for all \(n\) if and only if \(E\) has cotype \(q\) for all \(q>2\), and that a number less than \(l+n\) is sufficient for some \(n\) if and only if \(E\) has finite cotype. For \(k=1\) and \(m=2\) the latter is an open question of Bourgain; see \cite[Section~1.5]{ANN18}. There \(E\) is replaced by the dual space of the Lipschitz functions on the square, which has the same finite-dimensional subspaces up to constants.
\end{remark}


\begin{thebibliography}{99}
\bibitem{ANN18} A.~Andoni, A.~Naor and O.~Neiman, \emph{Snowflake universality of Wasserstein spaces}, Ann. Sci. \'Ec. Norm. Sup\'er. (4) 51 (2018), 657--700, arXiv:1509.08677.
\bibitem{AEM21} N.~Antoni\'c, M.~Erceg and M.~Mi\v sur, \emph{Distributions of anisotropic order and applications to H-distributions}, Anal. Appl. (Singap.) 19 (2021), 801--843.
\bibitem{Dist26} Claude Opus 5.6 (Anthropic) at effort max and GPT-6 Astra (OpenAI), \emph{Distributions}, first book of the reference \emph{Linear partial differential equations and microlocal analysis}, December 2026, \url{https://openmaths.org/references/microlocal-analysis/}.
\bibitem{DR14} J.~Delgado and M.~Ruzhansky, \emph{Schatten classes on compact manifolds: kernel conditions}, J. Funct. Anal. 267 (2014), 772--798, arXiv:1403.6158.
\bibitem{Gas60} H.~Gask, \emph{A proof of Schwartz's kernel theorem}, Math. Scand. 8 (1960), 327--332.
\bibitem{Gro55} A.~Grothendieck, \emph{Produits tensoriels topologiques et espaces nucl\'eaires}, Mem. Amer. Math. Soc. 16 (1955).
\bibitem{HorI} L.~H\"ormander, \emph{The analysis of linear partial differential operators I}, 2nd ed., Springer, Berlin, 1990.
\bibitem{Lit30} J.~E. Littlewood, \emph{On bounded bilinear forms in an infinite number of variables}, Quart. J. Math. Oxford Ser. 1 (1930), 164--174.
\bibitem{MP76} B.~Maurey and G.~Pisier, \emph{S\'eries de variables al\'eatoires vectorielles ind\'ependantes et propri\'et\'es g\'eom\'etriques des espaces de Banach}, Studia Math. 58 (1976), 45--90.
\bibitem{Mau61} K.~Maurin, \emph{Abbildungen vom Hilbert-Schmidtschen Typus und ihre Anwendungen}, Math. Scand. 9 (1961), 359--371.
\bibitem{Mis17} M.~Mi\v sur, \emph{H-distributions and compactness by compensation}, Ph.D. thesis, University of Zagreb, 2017.
\bibitem{Orl33} W.~Orlicz, \emph{\"Uber unbedingte Konvergenz in Funktionenr\"aumen} I, II, Studia Math. 4 (1933), 33--37 and 41--47.
\bibitem{Pee60} J.~Peetre, \emph{R\'ectification \`a l'article ``Une caract\'erisation abstraite des op\'erateurs diff\'erentiels''}, Math. Scand. 8 (1960), 116--120.
\bibitem{Sch50} L.~Schwartz, \emph{Th\'eorie des noyaux}, Proc. Internat. Congress of Mathematicians (Cambridge, Mass., 1950), vol.~I, 220--230.
\bibitem{Var67} N.~Th.~Varopoulos, \emph{Tensor algebras and harmonic analysis}, Acta Math. 119 (1967), 51--112.
\end{thebibliography}
\end{document}